\documentclass{amsart}
\usepackage[a4paper,top=2cm,bottom=2cm,left=3cm,right=3cm,centering,heightrounded,marginparwidth=3.5cm,marginparsep=.2cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cts}{\mathrm{cts}}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\cyc}{\mathbb Q/\mathbb Z}

\title[Two-leg profinite comparison]{Two-leg profinite comparison over the rational integers}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}

\hypersetup{pdftitle={Two-leg profinite comparison over the rational integers},pdfauthor={Lucas Duchet-Annez}}
\begin{document}
\begin{abstract}
Let \(\Pi\) be the Galois group of the maximal extension of \(\Q\) unramified outside a finite set of rational primes. We study profinite comparisons with \(\Pi\times\Pi\) equipped with a diagonal section and two compatible local actions at each unramified prime. We prove that comparison is an isomorphism exactly when opposite legs at distinct primes commute and the local families of leg characters are restrictions of global characters. If the comparison kernel is central and invisible to characters, we identify the largest possible kernel: it is the profinite exterior square of \(\Pi^{\ab}\) modulo the exterior squares of the decomposition groups for which local actions are given. Every quotient of this finite group occurs, by an explicit realization that preserves the diagonal section and all given local actions. A universal construction from separate local data need not satisfy either of the two comparison conditions.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Drinfeld's lemma identifies the product group in the fundamental group formalism appropriate to equal-characteristic products with partial Frobenius. The local theory of diamonds is developed in \cite[Lecture~16]{SW}. We study a different implication, formulated wholly in profinite groups: if a candidate comparison already supplies local two-leg actions and their common diagonal, which additional conditions identify its global group with a product? Local actions at different primes are not presumed to come from a common space. In particular, nothing below constructs a global mixed-characteristic analogue of Drinfeld's lemma.

Fix an integer \(N\geq 1\), put \(S=\Spec\Z[1/N]\), and choose a geometric generic point. Write \(\Pi=\pi_1(S)\), and let \(P\) be the set of primes not dividing \(N\). For each prime \(p\) fix a decomposition homomorphism
\[
 \iota_p:G_{\Q_p}\longrightarrow\Pi.
\]
Here \(G_{\Q_p}\) is the absolute Galois group. For \(p\in P\) inertia maps trivially; we use arithmetic Frobenius, which acts by \(x\mapsto x^p\) on residue fields. All groups and homomorphisms below are profinite and continuous unless otherwise stated. For subgroups, generation and commutator subgroups are taken with closure. Characters take values in the discrete group \(\cyc\).

\begin{definition}\label{def:datum}
A \emph{two-leg datum} is a group \(G\) with maps
\[
 f=(f_1,f_2):G\longrightarrow\Pi^2,\qquad
 \delta:\Pi\longrightarrow G,\qquad
 \lambda_p:G_{\Q_p}^2\longrightarrow G \quad (p\in P),
\]
such that \(f\delta\) is the diagonal, \(f\lambda_p=\iota_p\times\iota_p\), and \(\lambda_p(x,x)=\delta(\iota_p(x))\). We require that \(G\) be topologically generated by \(\delta(\Pi)\) and the images of the \(\lambda_p\) for \(p\in P\). A chart at a prime dividing \(N\) is an additional map with the same compatibilities; it is not required for generation.
\end{definition}

The first comparison theorem separates the character obstruction from a family of cross commutators.

\begin{theorem}\label{thm:main}
For a two-leg datum, \(f\) is always surjective. It is an isomorphism if and only if both of the following hold:
\begin{enumerate}
\item[(i)] for \(p,q\in P\) with \(p\ne q\), the subgroups \(\lambda_p(G_{\Q_p}\times1)\) and \(\lambda_q(1\times G_{\Q_q})\) commute elementwise;
\item[(ii)] for every character \(\psi:G\to\cyc\), there is a character \(\chi:\Pi\to\cyc\) such that \(\psi(\lambda_p(x,1))=\chi(\iota_p(x))\) for all \(p\in P\) and all \(x\in G_{\Q_p}\).
\end{enumerate}
\end{theorem}

To state the second theorem, set \(C=\Pi^{\ab}\) and write \(D_p\subset C\) for the image of \(\iota_p\) in the abelianization. Use \(\widehat{\bigwedge}^{\!2}C\) for the completed exterior square, the inverse limit of exterior squares of finite quotients of \(C\). If \(T\) is a set of primes dividing \(N\), put
\[
 R_{N,T}=
 \widehat{\bigwedge}^{\!2}C\big/
 \sum_{p\in T}\operatorname{im}
 \bigl(\widehat{\bigwedge}^{\!2}D_p\longrightarrow\widehat{\bigwedge}^{\!2}C\bigr).
\]
This is a finite abelian group. The notation records the permitted ramification in \(\Pi\) and the extra charts in the datum, not a choice of Frobenius lifts.

\begin{theorem}\label{thm:sharp}
Suppose that \(G\) has additional charts at the primes in \(T\), and that \(A=\ker(f)\) is central in \(G\). If \(f^{\ab}:G^{\ab}\to C^2\) is an isomorphism, then the cross-leg commutator induces a canonical surjection \(R_{N,T}\twoheadrightarrow A\). Conversely, every quotient of \(R_{N,T}\) occurs as the comparison kernel of such a datum, with the specified charts at \(T\).
\end{theorem}

The group calculations have classical antecedents. The image of a repeated quotient is a special case of the common-quotient description of subdirect products, usually called Goursat's lemma \cite{BSZ}. The cross commutator of a central extension of a product is the usual tensor contribution in the Schur multiplier of a direct product \cite{Karpilovsky}. The specific point here is that the local charts force this contribution to be alternating, remove the indicated exterior squares, and still permit every remaining quotient. The proof uses Tate's lifting theorem and cyclotomic class field theory for \(\Q\), rather than deriving these arithmetic inputs from the two-leg data.

At finite abelian level the same exterior-square quotient occurs
in Tate's description of the obstruction to the Hasse norm principle
when all ramified primes carry charts. We spell out the duality in
Subsection~\ref{sec:norm}. The realization in Theorem~\ref{thm:sharp}
also works for a selected subset of primes and supplies the specified
diagonal and local homomorphisms.

\section{Group-theoretic reduction and local gluing}

\begin{lemma}\label{lem:generate}
The images of the \(\iota_p\) for \(p\in P\) topologically generate \(\Pi\). In \(C\), the arithmetic Frobenius elements at these primes are dense.
\end{lemma}
\begin{proof}
In every finite quotient \(Q\) of \(\Pi\), Chebotarev \cite{Neukirch} gives a Frobenius element in every conjugacy class, regardless of the choices of decomposition homomorphisms. A proper subgroup \(H\subset Q\) does not meet all conjugacy classes: its conjugates have union of size at most \(1+[Q:H](|H|-1)<|Q|\). This proves the generation assertion. In a finite abelian quotient every conjugacy class is a singleton, proving density.
\end{proof}

Define \(U_{1,p}=\lambda_p(G_{\Q_p}\times1)\) and \(U_{2,p}=\lambda_p(1\times G_{\Q_p})\), and let \(G_i\) be the closed normal subgroup generated by all \(U_{i,p}\) for \(p\in P\).

\begin{proposition}\label{prop:kernel}
One has \(G_1=\ker(f_2)\), \(G_2=\ker(f_1)\) and \(\ker(f)=G_1\cap G_2\). Moreover, condition \textup{(i)} of Theorem~\ref{thm:main} is equivalent to \([G_1,G_2]=1\); when it holds, \(\ker(f)\) is central.
\end{proposition}
\begin{proof}
The closed image of \(f\) contains both axes by Lemma~\ref{lem:generate}, so it is \(\Pi^2\). The subgroup \(G_1\delta(\Pi)\) is closed by compactness, and it contains each \(U_{2,p}\) by diagonal compatibility. It therefore equals \(G\). Since \(f_2\delta=\mathrm{id}\) and \(f_2(G_1)=1\), the first kernel identity follows. The second is symmetric.

Suppose (i) holds. The opposite-leg subgroups at the same prime commute by definition. Thus, if \(H_i\) is the closed subgroup generated by all \(U_{i,p}\) without taking normal closure, then \(H_1\) and \(H_2\) commute. Their closed product contains \(\delta(\Pi)\) by diagonal compatibility and Lemma~\ref{lem:generate}. It is therefore all of \(G\); in particular both \(H_i\) are normal and equal their respective \(G_i\). The intersection of two commuting subgroups which generate \(G\) is central. The reverse implication is immediate.
\end{proof}

\begin{proposition}\label{prop:characters}
Condition \textup{(ii)} of Theorem~\ref{thm:main} holds if and only if \(f^{\ab}\) is an isomorphism.
\end{proposition}
\begin{proof}
If \(\psi\) factors through \(f\), the first component of its character on \(\Pi^2\) gives \(\chi\) as in (ii). Conversely, given such \(\chi\), put \(\eta=\psi\delta-\chi\). The characters \(\psi\) and \(\chi f_1+\eta f_2\) agree on the diagonal and on the first leg of each chart, and hence on the second leg by diagonal compatibility. The generation condition makes them equal. Since continuous characters separate points in profinite abelian groups, the proposition follows from surjectivity of \(f\).
\end{proof}

\begin{definition}\label{def:local}
Let \(G_{\mathrm{loc}}\) be the profinite colimit of the groups \(\Pi\) and \(G_{\Q_p}^2\), amalgamating the two maps from \(G_{\Q_p}\) given by \(\iota_p\) and the diagonal into \(G_{\Q_p}^2\), for all \(p\in P\). Equivalently, maps to a finite group are the compatible maps out of these pieces.
\end{definition}
The evident maps make \(G_{\mathrm{loc}}\) a two-leg datum. This is a universal group-theoretic gluing, not a claim that a particular geometric gluing has this fundamental group.

\begin{proposition}\label{prop:locality}
If \(\Pi\) has a nonabelian finite quotient, then \(G_{\mathrm{loc}}\) fails condition \textup{(i)}. If \(\Pi\) has a nontrivial finite abelian quotient, condition \textup{(ii)} also fails, even if each \(G_{\Q_p}\) in the colimit is replaced by its image in \(\Pi\).
\end{proposition}
\begin{proof}
For a nonabelian finite quotient \(a:\Pi\twoheadrightarrow Q\), some distinct primes \(p,q\in P\) have noncommuting Frobenius images by Lemma~\ref{lem:generate}. On the diagonal use \(a\); on the local groups use \(a\iota_v\) on the first leg for \(v\ne q\) and on the second leg at \(q\). These choices define a homomorphism to \(Q\) and realize the noncommuting pair. For \(N=6\), the splitting field of \(X^3-2\) gives \(Q=S_3\) with a transposition at \(5\) and a three-cycle at \(7\): the cubic modulo \(5\) has just one root, and modulo \(7\) it has none. This witness survives passage to the quotient of \(G_{\mathrm{loc}}\) by its centre, since \(S_3\) is centreless.

For the abelian assertion, choose \(v\in P\) where a finite character \(\chi\) of \(\Pi\) is nonzero on Frobenius. On the chart at \(v\), take \((x,y)\mapsto \chi(\iota_v(x))-\chi(\iota_v(y))\); on every other chart and on the diagonal, take zero. These maps land in one finite cyclic group and give a character of the colimit. Its leg-one family cannot be global by Chebotarev away from \(v\).
\end{proof}

\begin{remark}\label{rem:bounded}
For the unramified colimit with local factors \(\widehat{\Z}\), the possible leg-one families are the \emph{bounded-exponent} families in \(\prod_{p\in P}\cyc\), not the unrestricted product. Indeed, any continuous character from a profinite group to \(\cyc\) has finite image; conversely a common exponent permits a single finite cyclic target in the defining colimit. The same qualification applies if the factors are \(G_{\Q_p}\) or their decomposition images. In the unramified colimit the quotient of the bounded-exponent families by restrictions of global characters is uncountable: there are uncountably many families with values in \(\Z/2\Z\), and the global character group is countable since every finite extension of \(\Q\) is given by a polynomial over the countable field \(\Q\).
\end{remark}

\section{Characters of central extensions}

The following vanishing is the unramified form of Tate's lifting theorem for the rational field. We include the restriction on ramification explicitly.

\begin{lemma}\label{lem:tate}
For the trivial action on the discrete module \(\cyc\), one has \(H^2_{\cts}(\Pi,\cyc)=0\).
\end{lemma}
\begin{proof}
Let \(\Gamma=G_{\Q}\) and let \(\pi:\Gamma\twoheadrightarrow\Pi\) be the quotient. Represent a class by a normalized continuous cocycle \(c:\Pi^2\to\cyc\). By compactness, \(c\) has finite image. By Tate's theorem for \(\Gamma\) \cite[Section~6]{Serre}, there is a continuous cochain \(u:\Gamma\to\cyc\) with \(du=\pi^*c\). Again \(u\) has finite image, and in fact as a locally constant function on a compact profinite group it factors through a finite quotient. Therefore \(u|_{I_p}\) is trivial for all but finitely many \(p\nmid N\), where \(I_p\) denotes inertia in \(G_{\Q_p}\).

For such a prime \(p\nmid N\), the pullback of \(c\) to \(G_{\Q_p}\) comes from \(G_{\Q_p}/I_p\simeq\widehat{\Z}\). The cohomology class there is zero because \(\widehat{\Z}\) has cohomological dimension one for torsion discrete modules. Thus on \(G_{\Q_p}\) there is a primitive for \(\pi^*c\) trivial on inertia. Its difference from \(u|_{G_{\Q_p}}\) is a character. In particular \(u|_{I_p}\) is the pullback of a continuous character of \(\Z_p^\times\) by local reciprocity. By Kronecker--Weber \cite{Neukirch}, \(\Gamma^{\ab}=\prod_p\Z_p^\times\) under the cyclotomic character, and the image of \(I_p\) is precisely the factor at \(p\). Hence one global character can be chosen to agree with \(u\) on all \(I_p\) for \(p\nmid N\): take the just determined components at the finitely many primes where they are nonzero and the trivial component elsewhere. Here the local character is identified with a character of the inertia image under the global cyclotomic convention, so no sign choice in reciprocity is needed.

After subtracting this character, assume \(u\) is zero on all these inertia groups. On \(\ker(\pi)\), it is a homomorphism, and it is invariant there under conjugation by \(\Gamma\). The latter follows from \(du=\pi^*c\), since \(c\) is normalized and \(\pi(gk)=\pi(g)\) for \(k\in\ker(\pi)\). As \(\ker(\pi)\) is normally generated by these inertia groups, \(u\) vanishes on it. The same coboundary identity shows that \(u\) is constant on its cosets. It descends to a continuous primitive for \(c\) on \(\Pi\).
\end{proof}

\begin{proposition}\label{prop:extend}
Let \(f:G\twoheadrightarrow\Pi^2\) have central kernel \(A\); take \(G_1=f^{-1}(\Pi\times1)\) and \(G_2=f^{-1}(1\times\Pi)\). If \([G_1,G_2]=1\), every character of \(A\) extends to \(G\). Moreover, the natural map
\[
 A\longrightarrow\ker(G^{\ab}\longrightarrow C^2)
\]
is an isomorphism.
\end{proposition}
\begin{proof}
Given a character \(\xi\) of \(A\), quotient by \(\ker(\xi)\), a closed normal subgroup of \(G\). This reduces extension of the character to the case of finite \(A\). Each leg \(G_i\) is then a central extension of \(\Pi\) by \(A\). Such an extension admits a continuous set-theoretic section: choose an open normal subgroup of \(G_i\) meeting \(A\) trivially, invert its map to the open image in \(\Pi\), and choose lifts on the finitely many other cosets. For its resulting continuous two-cocycle, the pushforward by \(\xi\) is a coboundary by Lemma~\ref{lem:tate}. Equivalently, \(\xi\) extends to a character \(\psi_i\) of \(G_i\). As multiplication identifies \(G\) with \((G_1\times G_2)/\{(a,a^{-1}):a\in A\}\), the sum \(\psi_1+\psi_2\) descends to the required character. Applying this to all characters of \(A\) proves injectivity in the displayed map. Surjectivity follows from the right exactness of abelianization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Only sufficiency needs checking. By Proposition~\ref{prop:kernel}, condition (i) gives commuting leg preimages and central kernel. By Proposition~\ref{prop:characters}, condition (ii) gives injectivity on abelianizations. Now Proposition~\ref{prop:extend} gives \(A=1\).
\end{proof}

\section{The central obstruction and its realization}

Assume initially that \(A=\ker(f)\) is central, with no hypothesis on \(f^{\ab}\). Use additive notation for \(A\) and \(C\). For \(x,y\in\Pi\), choose lifts \(\widetilde x\) and \(\widetilde y\) of \((x,1)\) and \((1,y)\). Use the convention \([u,v]=uvu^{-1}v^{-1}\), and put
\[
 B(x,y)=[\widetilde x,\widetilde y]\in A.
\]

\begin{lemma}\label{lem:alternating}
The pairing \(B\) is well defined and descends to a continuous alternating bilinear map \(C\times C\to A\). It vanishes on \(D_p\times D_p\) for every prime for which a chart is specified.
\end{lemma}
\begin{proof}
Changing lifts by central elements does not change the commutator. The commutator identities, using centrality of the cross commutators, give multiplicativity in both variables, and therefore factorization through \(C\). The map is continuous since the product of the two quotient maps from the axis preimages is a quotient map between compact Hausdorff spaces. The chart at \(p\) furnishes commuting lifts for all pairs with both entries in \(\iota_p(G_{\Q_p})\), giving the asserted vanishing. In particular \(B(z,z)=0\) for each unramified Frobenius image \(z\) in \(C\). Density in Lemma~\ref{lem:generate} and continuity yield alternation everywhere.
\end{proof}

Write \(I=[G_1,G_2]\subseteq A\). This is the closed subgroup generated by the values of \(B\), not in general the set of individual values. Its quotient out of \(G\) gives commuting leg preimages. By Proposition~\ref{prop:extend}, every character of \(A/I\) extends to \(G/I\). In particular
\begin{equation}\label{eq:abisom}
 A/I \;\xrightarrow{\sim}\;\ker(G^{\ab}\longrightarrow C^2).
\end{equation}
Indeed, \(I\subseteq\overline{[G,G]}\) and thus abelianization does not change in passing to \(G/I\). This proves that \(I=A\) when \(f^{\ab}\) is an isomorphism.

\begin{lemma}\label{lem:exterior}
The group \(R_{N,T}\) is finite. Under the cyclotomic identification \(C=\prod_{\ell\mid N}\Z_\ell^\times\), the closed subgroup \(D_p\) for a prime \(p\mid N\) is generated by the full factor \(\Z_p^\times\) and the element with components \(p\) at every \(\ell\ne p\) and \(1\) at \(p\).
\end{lemma}
\begin{proof}
The formula for \(C\) follows from Kronecker--Weber with the stated ramification condition. For every prime \(r\), its pro-\(r\) component is a product of a finite group and at most one copy of \(\Z_r\). Thus its completed exterior square is finite: the square of the procyclic part vanishes and its completed tensor product with the finite part is finite. Only finitely many \(r\) occur, and cross terms from distinct primary parts vanish. The decomposition group projects onto the full \(p\)-factor by inertia. Modulo that factor its image is generated by arithmetic Frobenius in the remaining cyclotomic extensions; this acts by \(p\). The stated formula follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
For the upper bound, Lemma~\ref{lem:alternating} gives a canonical map from \(R_{N,T}\) to \(A\), whose image is \(I\). The completion causes no difficulty: a continuous pairing from a compact product into any finite quotient of \(A\) factors through finite quotients in both variables, and one may use their common refinement. If \(f^{\ab}\) is an isomorphism, \eqref{eq:abisom} gives \(I=A\).

For sharpness let \(R_{N,T}\twoheadrightarrow A\) be a quotient, and use
\[
 b(x,y)=\text{image of }x\wedge y\text{ in }A,\qquad x,y\in C.
\]
Write \(\bar x\) for the image of \(x\in\Pi\) in \(C\). Define \(G\) on \(\Pi^2\times A\) by multiplying as follows:
\begin{equation}\label{eq:group}
 (x,y,a)(x',y',a')=
 \bigl(xx',yy',a+a'+b(\bar x,\bar y')-b(\bar x,\bar x')\bigr).
\end{equation}
The correction is a continuous normalized two-cocycle by bilinearity. This defines a profinite group: after passage to sufficiently small open normal subgroups of \(\Pi\) killing the finite pairing in both slots, the law is the pullback of a law on a finite quotient, and one can further shrink those subgroups. The map \(f\) is projection to \(\Pi^2\), and \(\delta(x)=(x,x,0)\) is a homomorphism: the two terms in the cocycle cancel on the diagonal. For every prescribed prime take
\[
 \lambda_p(u,v)=(\iota_p(u),\iota_p(v),0).
\]
This is a homomorphism because the cocycle restricts to zero on \(D_p^2\); for \(p\in P\) this follows from \(D_p\) being procyclic and for \(p\in T\) from the definition of \(R_{N,T}\).

The cross commutator in \eqref{eq:group} is exactly \(b(\bar x,\bar y)\). To check generation, let \(H\) be the closed subgroup generated by the required charts and the diagonal. Its image in \(\Pi^2\) is surjective by Lemma~\ref{lem:generate}. Hence we may take the two axis lifts in \(H\). Their commutators generate \(A\) by the definition of the exterior square and the surjectivity of \(R_{N,T}\to A\). Thus \(A\subseteq H\) and \(H=G\). The same commutator calculation gives \(A\subseteq\overline{[G,G]}\), so \(f^{\ab}\) is an isomorphism.
\end{proof}

The term \(-b(\bar x,\bar x')\) in \eqref{eq:group} is needed to split the diagonal. It is not necessary to split both leg extensions. In particular the realization does not require the kernel to be of exponent two or rely on a quadratic refinement.

\begin{example}[A chart eliminating the obstruction]
Take \(N=6\). The pro-\(2\) component of \(C\) is \(C_2\times\Z_2\times C_2\), and the pro-\(3\) component is procyclic. Hence \(R_{6,\varnothing}\cong C_2^3\), all of which can occur as a hidden kernel. If the chart at \(2\) is supplied, \(D_2=C\), since \(2\) topologically generates \(\Z_3^\times\). For each \(k\ge 1\), the order of \(2\) modulo \(3^k\) is \(2\cdot3^{k-1}\), by the binomial theorem applied successively to \(4=1+3\). Thus \(R_{6,\{2\}}=0\).
\end{example}

\begin{example}[An odd kernel with all charts]
Take \(N=7\cdot181\) and \(T=\{7,181\}\). The order-three quotients of the two local unit groups give a quotient \(C\twoheadrightarrow (\Z/3\Z)^2\). The image of each of \(D_7\) and \(D_{181}\) is confined to its own axis: \(181\) is \(-1\) modulo \(7\), hence a cube, and \(7^{60}\equiv1\pmod{181}\), so \(7\) is a cube modulo \(181\). For the latter congruence, \(7^3\equiv-19\), \(7^6\equiv-1\pmod{181}\), and \(60\) is divisible by \(12\). The alternating determinant on this quotient therefore factors through \(R_{7\cdot181,T}\) and is nonzero. The realization above gives a comparison with kernel \(C_3\) and every finite-prime chart, invisible to abelianization.
\end{example}

\subsection{Finite abelian quotients and the Hasse norm principle}\label{sec:norm}

Let \(C\twoheadrightarrow B\) be a finite quotient, with corresponding
abelian extension \(K/\Q\). Write \(B_v\) for its decomposition groups,
and set
\[
 R(B,T)=\bigwedge^2 B\big/
   \sum_{p\in T}\operatorname{im}(\bigwedge^2 B_p\to\bigwedge^2 B).
\]
For a finite abelian group \(M\), put \(M^\vee=\operatorname{Hom}(M,\cyc)\).
The exact sequence of trivial modules
\(0\to\Z\to\Q\to\cyc\to0\) gives
\(H^3(B,\Z)\simeq H^2(B,\cyc)\) by averaging.
The universal coefficient theorem and divisibility of \(\cyc\)
identify the latter group with \(H_2(B,\Z)^\vee\).
The natural Schur multiplier formula
\(H_2(B,\Z)=\bigwedge^2 B\) for abelian groups \cite{Karpilovsky}
therefore gives
\[
 R(B,T)^\vee \simeq
 \ker\left(H^3(B,\Z)\longrightarrow
                 \prod_{p\in T}H^3(B_p,\Z)\right).
\]
Indeed, restriction is dual to the map on exterior squares induced
by inclusion. For \(T\) containing all primes ramified in \(K\),
the remaining decomposition groups, including the archimedean one,
are cyclic and contribute zero. By Tate's theorem
\cite[Theorem~6.1]{FLN} the displayed kernel is then the dual of the
Tate--Shafarevich group of the norm-one torus of \(K/\Q\).
Thus \(R(B,T)\) identifies in this case with the group of rational
numbers that are norms everywhere locally, modulo global norms.
For smaller \(T\) the displayed kernel imposes only the listed
local conditions.

Finally \(R_{N,T}=\varprojlim_B R(B,T)\). The maps from the completed
exterior square onto the finite exterior squares are surjective,
since wedges of generators lift. The sum of the local images is
compact, as \(T\) is finite, and projects onto the corresponding sum
at each level. Hence membership in that sum can be tested on all
finite levels, proving injectivity. Compactness and surjectivity at
each level give surjectivity onto the limit. This comparison uses
the maps induced by the finite group quotients throughout.

\section{Comparison with ordinary scheme powers}

Ordinary powers over the arithmetic base have a different behaviour from the axiomatic data of Definition~\ref{def:datum}. We give a criterion that distinguishes a repeated geometric quotient from repeated copies of its arithmetic part.

\begin{proposition}\label{prop:scheme}
Let \(Z\) be smooth, separated and of finite type over \(S\), with geometrically connected fibres and a section. Put \(K=\ker(\pi_1(Z)\to\Pi)\), where base points are on the section. Projection identifies
\[
 \pi_1(Z_S^m)=K^m\rtimes\Pi\qquad(m\geq 1),
\]
with diagonal action on \(K^m\), and the geometric generic fibre has image \(K^m\). If \(r:K\rtimes\Pi\twoheadrightarrow Q\) is a continuous quotient and \(L=r(K)\), then its repeated image on \(Z_S^m\) is
\[
 \underbrace{Q\times_{Q/L}\cdots\times_{Q/L}Q}_{m\ \mathrm{factors}}.
\]
The image of the geometric generic fibre in this group is \(L^m\). In particular for \(m\ge 2\), the repeated image is \(Q^m\) exactly when \(L=Q\); in this case the residual action of the section on each factor is inner.
\end{proposition}
\begin{proof}
Over \(\Q\), the fundamental exact sequence with the chosen section and characteristic-zero K\"unneth (\cite[Expos\'es~X, XII]{SGA1}) give \(\pi_1(Z_\Q^m)=K_\Q^m\rtimes G_\Q\), where \(K_\Q=\pi_1(Z_{\overline\Q})\). This group surjects onto \(\pi_1(Z_S^m)\): a connected finite \'{e}tale cover of the normal connected scheme \(Z_S^m\) is integral and remains connected on the dense generic fibre. The images of the generic axes and the section therefore generate. The projections give a surjection to \(K^m\rtimes\Pi\) because the axes hit each of its kernel factors and the section hits the structural factor. An element in the kernel lifts to \((k_1,\ldots,k_m,\gamma)\) in the generic presentation. Its section part is trivial in \(\pi_1(Z_S^m)\), since \(\gamma\) is trivial in \(\Pi\). Each generic axis part factors through the corresponding integral \(\pi_1(Z)\), in which it too is trivial. This proves injectivity as well as the claim about the geometric generic fibre.

For the repeated image, put \(a=r|_K\) and \(d=r|_\Pi\). Its tuples are \((a(k_i)d(\gamma))_{i=1}^m\). They have common image in \(Q/L\), and every tuple with common image has this form, since \(d\) surjects onto \(Q/L\) and the remaining factors can be lifted independently to \(K\). The diagonal map of schemes induces repetition, hence the diagonal map on the repeated quotient. Finally the action of \(\gamma\) on \(L\) is conjugation by \(d(\gamma)\), which proves the last assertion when \(L=Q\).
\end{proof}

\begin{example}[Outer arithmetic action is not independence]\label{ex:torus}
Take \(N=6\) and let \(E\to S\) be the finite \'etale scheme cut out by
\(u^3-2\). Let \(Z=\operatorname{Res}_{E/S}\mathbb G_m\) be pointed by the unit. This is a torus, since the cubic discriminant is a unit. The geometric generic fibre is a split three-dimensional torus, whose fundamental group is abelian by comparison over \(\mathbb C\). Hence \(K\) is abelian. Multiplication by \(2\) gives a finite \'etale cover. Its geometric
translation group is \(Z[2](\overline\Q)\cong(\Z/2\Z)^3\). The unit section acts on this group by permuting the cubic roots; its image is \(S_3\) by irreducibility and the nonsquare discriminant. The affine monodromy is precisely \((\Z/2\Z)^3\rtimes S_3\), since the geometric translations act regularly and the section fixes the unit in the fibre. Thus the arithmetic action on \(K\) is outer, as an action on an abelian group with nontrivial image. Nevertheless Proposition~\ref{prop:scheme} forbids independent copies of any nonabelian repeated quotient of this torus. On its arithmetic \(S_3\)-quotient, the repeated image is just the diagonal.
\end{example}

\begin{remark}
Neither ordinary scheme powers nor the local colimit settle a comparison for a different geometry. A mixed chart with legs at \(p\) and \(q\) would produce a homomorphism \(G_{\Q_p}\times G_{\Q_q}\to G\) with restrictions \(\lambda_p(\cdot,1)\) and \(\lambda_q(1,\cdot)\). For a fixed ordered pair, existence of this homomorphism is exactly elementwise commutation; multiplication gives the unique map when it exists. This reformulates condition (i), but the abstract criterion supplies no geometric mixed chart, no Hecke action and no comparison of a Hecke operator with Frobenius.
\end{remark}

\end{document}